\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amssymb,microtype}
\usepackage[a4paper,textwidth=151mm,textheight=248mm,centering,headsep=12pt]{geometry}
\usepackage[unicode=true,hidelinks]{hyperref}
\hypersetup{pdfauthor={Guoqing Wang and Jun Yue},
  pdftitle={The growth of the Erd\H{o}s--Tuza rainbow threshold},
  pdfsubject={Extremal graph theory and local anti-Ramsey numbers}}
\makeatletter
\def\@settitle{\begin{center}\Large\bfseries \@title\par\end{center}}
\def\@setauthors{\begingroup\author@andify\authors
  \begin{center}\large\scshape\authors\par\end{center}\endgroup}
\makeatother
\newtheorem{theorem}{Theorem}[section]
\newtheorem*{problem}{Problem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\newcommand{\rwE}{\mathbb{E}}
\newcommand{\rwJ}{\mathcal J}
\newcommand{\rwR}{\mathcal R}
\newcommand{\rwC}{\mathcal C}
\newcommand{\ceil}[1]{\lceil #1\rceil}
\newcommand{\ke}{\kappa_{\mathrm e}}
\newcommand{\kv}{\kappa_{\mathrm v}}
\newcommand{\eps}{\varepsilon}
\newcommand{\rwZ}{\mathbb Z}
\title[The Erd\H{o}s--Tuza rainbow threshold]{The growth of the Erd\H{o}s--Tuza rainbow threshold}
\author[G. Wang]{Guoqing Wang}
\address{\textup{Guoqing Wang}\newline School of Mathematical Sciences, Tiangong University,\newline Tianjin 300387, P.R. China}
\email{gqwang1979@aliyun.com}
\author[J. Yue]{Jun Yue}
\address{\textup{Jun Yue}\newline School of Mathematical Sciences, Tiangong University,\newline Tianjin 300387, P.R. China}
\email{yuejun06@126.com}
\newtheorem{proposition}[theorem]{Proposition}
\date{}
\newcommand{\ARd}{\operatorname{AR}_{\mathrm d}}
\newcommand{\ARs}{\operatorname{AR}_{\mathrm s}}
\newcommand{\Fm}{\mathcal F_m}
\begin{document}
\begin{abstract}
For a graph $F$, let $k(F)$ be the least positive integer $k$ such
that, for some $\eps>0$ and all sufficiently large $n$, every
edge-colouring of $K_n$ with $k$ colours and minimum degree at least
$(1-\eps)n/k$ in each colour class contains a rainbow copy of $F$, that is, a copy whose edges have
pairwise distinct colours.
Erd\H{o}s and Tuza asked whether $k(F)$ can exceed $m+1$ for
a graph $F$ with $m$ edges, and how large $k(F)$ can be in terms
of the order or size of $F$. In this paper, we show that
$k(F)$ can exceed $m+1$ by an arbitrarily large factor and determine
its maximum up to constant factors, proving that
$$\max_{|E(F)|=m} k(F)=\Theta\!\left(\frac{m^{3/2}}{\log m}\right).$$
We also prove that there exists an absolute constant $\gamma>0$
such that, for all sufficiently large $m$, every edge-colouring of
$K_n$ in which each colour has maximum degree at most
$\gamma n\log m/m^{3/2}$ contains a rainbow copy of every graph
with $m$ edges and at most $n$ vertices.
\end{abstract}
\maketitle

\section{Introduction}

Throughout this paper, all graphs are finite and simple, and all
logarithms are natural. A subgraph of an edge-coloured graph is
\emph{rainbow} if its edges have pairwise distinct colours. Given an
edge-colouring of $K_n$ with colours $1,\ldots,k$, let $d_i(x)$ denote
the number of edges of colour $i$ incident with $x$.

Erd\H{o}s and Tuza~\cite{ET} studied rainbow subgraphs of complete
graphs in edge-colourings in which the colours occur nearly equally
often at each vertex. In particular, they asked whether $m$ or
$m+1$ colours suffice to force a rainbow copy of a prescribed
$m$-edge graph under their balance conditions. Axenovich and
Clemen~\cite{AC} gave negative answers to these two questions
by constructing colourings that have equal colour-degrees at
each vertex and contain no rainbow clique of the required order.

For a graph $F$, let $k(F)$ be the least positive integer $k$
such that, for some $\eps>0$ and every positive integer $n$,
every edge-colouring of $K_n$ with $k$ colours satisfying
\begin{equation}\label{eq:balance}
 d_i(x)\ge (1-\eps)\frac nk
 \qquad (x\in V(K_n),\ 1\le i\le k)
\end{equation}
contains a rainbow copy of $F$. As \eqref{eq:balance} implies
$n\ge1/\eps$, we may restrict attention to sufficiently large $n$
by decreasing $\eps$. It follows that isolated vertices do not affect
$k(F)$. Erd\H{o}s and Tuza posed the following problem.

\begin{problem}[Erd\H{o}s and Tuza~\protect{\cite{ET}}]
Can $k(F)$ exceed $|E(F)|+1$? How large can $k(F)$ be in terms of
the order or size of $F$?
\end{problem}

To study the growth of $k(F)$ in terms of the order and size of
$F$, define
$$
 \kv(v):=\max_{|V(F)|=v}k(F)
 \qquad\text{and}\qquad
 \ke(m):=\max_{|E(F)|=m}k(F).
$$
Since every graph of order $v$ is a subgraph of $K_v$, we have
$\kv(v)=k(K_v)$. Our main result determines the order of magnitude
of $\ke(m)$.

\begin{theorem}\label{thm:main}
As $m\to\infty$,
$$
       \ke(m)=\Theta\!\left(\frac{m^{3/2}}{\log m}\right).
$$
\end{theorem}

Combining the upper bound in Theorem~\ref{thm:main} with the
construction in Lemma~\ref{lem:lower} gives
$$
 \kv(v)=k(K_v)=\Theta\!\left(\frac{v^3}{\log v}\right).
$$
In particular, $k(F)$ can exceed $|E(F)|+1$ by an arbitrarily large
factor. The graph $F_m^\ast$ consisting of a clique $K_r$ and a
disjoint matching of size $m-\binom r2$, where $r$ is the largest
integer with $\binom r2\le m$, attains the lower bound in
Theorem~\ref{thm:main} up to a constant factor.

For the upper bound, we consider a more general class of
edge-colourings. For a positive integer $b$, an edge-colouring is
\emph{locally $b$-bounded} if each vertex is incident with at most
$b$ edges of each colour. The \emph{local anti-Ramsey number}
$g(b,F)$ is the least integer $n$ such that every locally
$b$-bounded edge-colouring of $K_n$ contains a rainbow copy of
$F$~\cite{AJMP,GH}.
If a colouring satisfies \eqref{eq:balance} with $\eps\le1/k$,
then summing over all colours other than $i$ gives
\begin{equation}\label{eq:convert}
 d_i(x)\le n-1-(k-1)(1-\eps)n/k\le 2n/k.
\end{equation}
Thus an upper bound for locally bounded colourings yields an
upper bound for the threshold $k(F)$.

Locally $1$-bounded colourings are precisely the proper
edge-colourings. For $g(1,K_r)$, Babai~\cite{Babai} proved a
lower bound of order $r^3/\log r$, and Alon, Lefmann and
R\"odl~\cite{ALR} obtained a matching upper bound.
Alon, Jiang, Miller and Pritikin extended these bounds to arbitrary
$b$.

\begin{theorem}[\protect{\cite{AJMP}}]\label{ext:ajmp}
There are absolute constants $c,C>0$ such that, for all integers
$b\ge1$ and $r\ge3$,
$$
 c\,br^3/\log r\le g(b,K_r)\le C\,br^3/\log r.
$$
\end{theorem}

Let $\Fm$ denote the family of graphs with $m$ edges and
no isolated vertices. A graph is \emph{$d$-degenerate} if
every nonempty subgraph has a vertex of degree at most $d$; its
degeneracy is the least such $d$. For $F\in\Fm$ of order $v$
and degeneracy $d$, Gilboa and Hefetz~\cite{GH} state the bound
$g(b,F)\le bdm-bd+v$. Proposition~\ref{prop:deg} gives an
independent bound $g(b,F)\le7bdm$. Since $\binom{d+1}{2}\le m$
and $K_r\subseteq F_m^\ast$, this bound and
Theorem~\ref{ext:ajmp} give
$$
 c_1\frac{bm^{3/2}}{\log m}
 \le\max_{F\in\Fm}g(b,F)\le C_1bm^{3/2}
$$
for absolute constants $c_1,C_1>0$, all sufficiently large $m$
and all integers $b\ge1$. The next theorem closes this logarithmic gap and implies the
upper bound in Theorem~\ref{thm:main}.

\begin{theorem}\label{thm:local}
There exists an absolute constant $\gamma>0$ such that, for all
sufficiently large $m$, every edge-colouring of $K_n$ with colour
set $\mathcal C$ satisfying
\begin{equation}\label{eq:local}
          \max_{\substack{x\in V(K_n)\\i\in\mathcal C}} d_i(x)
          \le \gamma\,\frac{n\log m}{m^{3/2}}
\end{equation}
contains a rainbow copy of every graph with $m$ edges and at most
$n$ vertices.
\end{theorem}

Theorem~\ref{thm:local} and the lower bound in
Theorem~\ref{ext:ajmp} determine the maximum of $g(b,F)$
over $\Fm$, up to a constant factor.

\begin{corollary}\label{cor:local}
As $m\to\infty$, uniformly over all integers $b\ge1$,
$$
 \max_{F\in\Fm} g(b,F)=\Theta\!\left(\frac{b m^{3/2}}{\log m}\right).
$$
\end{corollary}

The remainder of the paper is organized as follows.
Section~\ref{sec:aux} collects auxiliary results, and
Section~\ref{sec:upper} proves Theorem~\ref{thm:local}.
Section~\ref{sec:lower} completes the proofs of Theorem~\ref{thm:main}
and Corollary~\ref{cor:local} and derives applications to degree
and size anti-Ramsey numbers and graphs of bounded degeneracy.

\section{Auxiliary results}\label{sec:aux}

In this section, we establish the auxiliary results needed for
the proof of Theorem~\ref{thm:local}. We begin by recalling some
hypergraph terminology.
All hypergraphs are finite and simple unless otherwise specified.
For a hypergraph $\mathcal H$, let $d_{\mathcal H}(x)$ denote the
number of edges containing $x$, and let $\Delta(\mathcal H)$ denote
its maximum degree. A hypergraph is \emph{linear} if any two distinct
edges intersect in at most one vertex. A \emph{Berge cycle} of length
$a\ge2$ consists of distinct edges $E_1,\ldots,E_a$ and distinct
vertices $x_1,\ldots,x_a$ such that $x_i\in E_i\cap E_{i+1}$ for each
$i$, with subscripts read modulo $a$. A hypergraph has \emph{Berge
girth} at least five if it contains no Berge cycle of length two,
three or four. In particular, such a hypergraph is linear.
Hereafter, girth of a hypergraph refers to Berge girth.

\subsection{A sparse hypergraph of colour conflicts}\label{sec:sample}
We first find a set of vertices in which disjoint edges of the
same colour define a sparse $4$-uniform hypergraph of girth at
least five. Fix $\gamma>0$ and an edge-colouring $\chi$ of
$K_n$ with $n\ge2$ satisfying \eqref{eq:local}. Throughout
this subsection, all asymptotic estimates are as $m\to\infty$,
uniformly in the colourings and host orders $n$, with $\gamma$
fixed. Set
$$
 R=\sqrt m,\qquad M=\ceil{m^{0.51}},\qquad
 p=\gamma\frac{\log m}{R^3},\qquad B=M^3p .
$$
The choice of $M$ provides a small polynomial margin over
$m^{1/2}$. By \eqref{eq:local}, $d_i(x)\le pn$ for every
vertex $x$ and colour $i$. As $K_n$ has an edge, $pn\ge1$,
so $n\ge1/p$.
We have $B=m^{0.03+o(1)}\to\infty$, $B^4=o(M)$ and
$M^2/n\le M^2p=o(1)$.

For distinct $x,y\in V(K_n)$, define
$$
 \rho(x,y)=\frac{1}{n}
  \bigl|\{z\in V(K_n)\setminus\{x,y\}:\chi(xz)=\chi(yz)\}\bigr|,
       \qquad \rho(x,x)=0 .
$$
If $x$ is fixed and $Y$ is uniform on $V(K_n)$, then
\begin{equation}\label{eq:rho}
 \rwE\rho(x,Y)\le p .
\end{equation}
Indeed, summing over the common endpoints $z$ gives
$$
 \rwE\rho(x,Y)
 =\frac1{n^2}\sum_{z\ne x}
   |\{y\in V(K_n)\setminus\{x,z\}:\chi(zy)=\chi(zx)\}|
 \le\frac{(n-1)pn}{n^2}\le p.
$$
The function $\rho$ will control colour repetitions in the
extension argument in Subsection~\ref{sec:extension}.

\begin{lemma}\label{lem:sample}
There exists a set $P\subseteq V(K_n)$ of size $N=(1-o(1))M$
such that $K_n[P]$ is properly edge-coloured and
\begin{equation}\label{eq:pool}
                 \sum_{\{x,y\}\subseteq P}\rho(x,y)\le \frac1{16}.
\end{equation}
Let $\rwJ$ be the $4$-uniform hypergraph on $P$ whose edges are
the sets of four vertices spanning two disjoint edges of the same
colour in $K_n$. Then $\rwJ$ has girth at least five and
$\Delta(\rwJ)\le2B$.
\end{lemma}

\begin{proof}
Choose $X_1,\ldots,X_M$ independently and uniformly from $V(K_n)$.
Let $\mathcal H$ be the hypergraph on $[M]=\{1,\ldots,M\}$
whose edges are the $4$-sets of indices whose images are distinct
and span a monochromatic perfect matching. Conditional on the
images of any three of the four indices, the probability that the
$4$-set is an edge of $\mathcal H$ is at most $3p$: if the
three images are not distinct, the probability is zero; otherwise,
each of the three possible perfect matchings allows at most $pn$
choices for the fourth image, by the bound on the colour-degree.
More generally, suppose each of $a$ prescribed $4$-sets has a
private index (an index in none of the other sets). Expose all
images except that of one private index from each set. Conditional
on the exposed images, the $a$ edge events depend on distinct
unexposed images and are independent. Thus the probability that
all $a$ sets are edges is at most $(3p)^a$.

Fix $i$ and condition on $X_i$. Write
$X=d_{\mathcal H}(i)=\sum_T I_T$, where the sum is over triples
$T\subseteq[M]\setminus\{i\}$ and $I_T$ is the indicator of the
event that $\{i\}\cup T$ is an edge. All expectations and
variances in this paragraph are conditional on $X_i$. We have $\rwE X\le3p\binom{M-1}{3}\le B$.
Indicators associated with disjoint triples are conditionally
independent. For distinct intersecting triples $T,T'$, expose all images except
one index in each of $T\setminus T'$ and $T'\setminus T$.
The same exposure argument gives $\rwE(I_TI_{T'})\le9p^2$. There are $O(M^5)$ ordered pairs of distinct
intersecting triples. Since $\operatorname{Var} I_T\le\rwE I_T$ and
$M^5p^2=B^2/M$,
$$
 \operatorname{Var}X\le \rwE X+O(M^5p^2)=O(B+B^2/M).
$$
Chebyshev's inequality gives $\Pr(X>2B)=O(B^{-1}+M^{-1})=o(1)$
uniformly in $X_i$. Summing over $i$, we find that the expected number of indices of degree exceeding $2B$ is $o(M)$.

The expected number of pairs of indices with equal images is
$\binom M2/n\le M^2p/2=o(1)$. To count triples whose distinct
images span two incident edges of the same colour, designate a
common endpoint and expose its image and the image of one other
index. If these images are distinct, there are at most $pn$ choices
for the third image; if they coincide, the event is impossible.
Summing over triples and the three choices of common endpoint, the
expected number of such configurations is $O(M^3p)=O(B)=o(M)$.

To estimate the number of short Berge cycles, first count pairs
of distinct edges sharing at least two indices.
Their union has size at most six, and each edge has a private index.
The expected number of such pairs is therefore
$O(M^6p^2)=O(B^2)=o(M)$. Next, for $a=3,4$, count Berge cycles of
length $a$ in which consecutive edges meet in exactly one index and
nonconsecutive edges are disjoint. Each cycle uses $3a$ distinct
indices, with two private indices in each edge. By the exposure
bound, the expected number of these cycles is
$$
 O(M^{3a}p^a)=O(B^a)=o(M).
$$

To see that these counts suffice, note that eliminating all pairs
of edges that meet in at least two vertices makes the hypergraph
linear, so every Berge triangle has the form counted above.
After these triangles are eliminated, opposite edges of any
remaining Berge four-cycle must be disjoint.
Indeed, if opposite edges meet, their intersection and the two
intersection vertices on an intervening edge give a Berge triangle.
The three intersection vertices are distinct: equality of two
would contradict linearity or the distinctness of the intersection
vertices of the original Berge four-cycle. Hence every remaining
Berge four-cycle has the form counted above.

Let $Z$ be the total number of the counted defects, including the
high-degree indices. Thus
$\rwE Z=o(M)$. With $W=\sum_{1\le i<j\le M}\rho(X_i,X_j)$,
\eqref{eq:rho} gives
$$
 \rwE(Z/M+16W)\le o(1)+16\binom M2p=o(1).
$$
Fix a realization in which $Z/M+16W$ does not exceed its
expectation. By nonnegativity, $Z=o(M)$ and $W=o(1)$.

Mark every high-degree index and one index from each other defect
in the fixed sample. Delete the at most $Z$ marked indices, taking
the induced hypergraph (not the traces of edges) on the surviving
indices. Since vertex deletion cannot create edges or cycles or
increase degrees, the preceding counts show that the surviving
hypergraph has girth at least five and maximum degree at most $2B$. The remaining images form a set $P$ of size
$N\ge M-Z=(1-o(1))M$, with $N\le M$, and $K_n[P]$ is properly
edge-coloured. The map $i\mapsto X_i$ identifies the induced
hypergraph on the surviving indices with $\rwJ$ on $P$.
Since $\rho$ is nonnegative, the sum in \eqref{eq:pool} is at
most $W=o(1)$, and hence at most $1/16$ for large $m$.
\end{proof}

\subsection{Random greedy independent sets}
Since $K_n[P]$ is properly edge-coloured, the independent sets
of $\rwJ$ are precisely the vertex sets of rainbow cliques in
$K_n[P]$. To extend an embedding beyond such a clique, we need
estimates for the residual degrees of the remaining vertices.

The random greedy independent set process in a $4$-uniform
hypergraph $\mathcal H$ starts with $A_0=\varnothing$. At step
$i$, let $S_i$ be the set of \emph{open} vertices, namely the
vertices $x\notin A_i$ such that $A_i\cup\{x\}$ is independent.
If $S_i=\varnothing$, the process stops; otherwise, choose
$x$ uniformly from $S_i$ and put $A_{i+1}=A_i\cup\{x\}$.

The \emph{residual hypergraph} on $S_i$
consists of the inclusion-minimal traces $E\cap S_i$ over all
$E\in E(\mathcal H)$ with $E\subseteq A_i\cup S_i$. Each such trace
has at least two vertices, since $A_i$ is independent and every
vertex of $S_i$ is open. Choosing all vertices of a trace in later steps would complete
an edge of $\mathcal H$. Only the inclusion-minimal traces are
needed, as every other trace contains one of them. Let
$d_j^{(i)}(x)$ denote the number of residual edges of size $j$
containing $x$.

In the proof of their independent-set theorem, Bennett and
Bohman~\cite{BB} establish concentration estimates for the number
of open vertices and the residual degrees. The following theorem
is a specialization of these estimates to linear $4$-uniform
hypergraphs. For completeness, we include the details of the
deduction.

\begin{theorem}\label{ext:bb}
Fix $0<\eta<1/3$. There is a constant $\zeta=\zeta(\eta)>0$ such
that the following holds for every linear $D$-regular $4$-uniform
hypergraph on $N$ vertices with $D>N^\eta$. With probability $1-o(1)$
as $N\to\infty$, the process reaches every integer step $i$ with
$$
 1\le t=\frac{iD^{1/3}}N\le\zeta(\log N)^{1/3}.
$$
Writing $q=\exp(-t^3)$, we have, uniformly over such hypergraphs,
these steps, $x\in S_i$ and $j\in\{2,3,4\}$,
$$
 |S_i|=(1+o(1))Nq,\qquad
 d_j^{(i)}(x)=(1+o(1))\binom{3}{j-1}D^{(j-1)/3}t^{4-j}q^{j-1}.
$$
\end{theorem}

\begin{proof}
Take $r=4$ and $\eps=\eta/2$ in Theorem~1.1 of \cite{BB}.
We have $D>N^\eps$. By linearity, the maximum pair and triple
codegrees $\Delta_2(\mathcal H)$ and $\Delta_3(\mathcal H)$,
in the notation of \cite{BB}, are at most one. Thus
$$
 \Delta_2(\mathcal H)<D^{2/3-\eps},
 \qquad \Delta_3(\mathcal H)<D^{1/3-\eps}.
$$
Moreover, no two distinct edges share three vertices, so
$\Gamma(\mathcal H)=0<D^{1-\eps}$ in the notation of \cite{BB}.
The hypotheses of their theorem are therefore satisfied, and
their residual hypergraph consists of the minimal traces above.

By the stopping-time analysis in Section~4 of \cite{BB}, with
probability $1-o(1)$ the process reaches all integer steps for
which $0\le t<\zeta_0(\log N)^{1/3}$, where $\zeta_0>0$ depends
only on $\eps$; estimates (8) and (9) of \cite{BB} hold
simultaneously at these steps. The trajectory for residual
$j$-degrees is
$$
 s_j(t)=\binom{3}{j-1}D^{(j-1)/3}t^{4-j}q^{j-1}.
$$
For $j=2,3$, write $d_j^+(i,x)$ and $d_j^-(i,x)$ for the
cumulative numbers of residual $j$-edges containing $x$ created
and destroyed, respectively, up to step $i$. For $x\in S_i$,
$d_j^{(i)}(x)=d_j^+(i,x)-d_j^-(i,x)$; the difference of the
corresponding trajectories in \cite{BB} is $s_j(t)$.
For $j=4$, we have $d_4^{(i)}(x)=D-d_4^-(i,x)$, and the
loss trajectory is $D(1-q^3)$. Hence the degree trajectory is
$s_4(t)=Dq^3$.

For $4$-uniform hypergraphs the error functions in Section~4.2
of \cite{BB} have the form
$(1+t^{6-j})\exp(a t+b t^3)q^j$ for $j=2,3,4$ and
$(1+t^2)\exp(a t+b t^3)q^2$ for the number of open vertices,
where $a,b>0$ are fixed constants. Since $q\le1$, these
functions are all bounded by $f(t)=C(1+t)^C\exp(C(t+t^3))$ for a constant
$C>0$ depending only on the fixed uniformity. Consequently, for
some $\delta>0$ depending only on $\eta$, estimates (8) and (9)
imply
$$
 \begin{aligned}
 \bigl||S_i|-Nq\bigr|&\le ND^{-\delta}f(t),\\
 |d_j^{(i)}(x)-s_j(t)|&\le 2D^{(j-1)/3-\delta}f(t)
 \end{aligned}
$$
uniformly over the indicated steps, $x\in S_i$ and $j=2,3,4$.
The factor two allows for errors in both the cumulative gains
and the cumulative losses.

Choose $0<\zeta<\zeta_0$ with $(C+3)\zeta^3<\eta\delta/2$.
For $1\le t\le\zeta(\log N)^{1/3}$, we have
$s_j(t)\ge D^{(j-1)/3}q^3$, since $t\ge1$, $q\le1$ and $j\le4$.
Also $Nq\ge Nq^3$. Thus the relative errors are bounded above by
$$
 2D^{-\delta}f(t)q^{-3}
 \le N^{-\eta\delta+(C+3)\zeta^3+o(1)}=o(1),
$$
uniformly throughout this range and over all hypergraphs in the
statement, since $C$, $\delta$ and $\zeta$ depend only on the fixed
uniformity and $\eta$.
\end{proof}

The hypergraph in Lemma~\ref{lem:sample} need not be regular.
The following lemma supplies a regular linear extension on the
same vertex set, to which Theorem~\ref{ext:bb} applies.

\begin{lemma}\label{lem:complete}
Let $\rwJ$ be a linear $4$-uniform hypergraph on $N$ vertices with
$\Delta(\rwJ)\le D/2$, where $D$ is a positive multiple of four and
$D=o(N)$. For all sufficiently large $N$, there is a linear $D$-regular
$4$-uniform hypergraph on the same vertex set containing $\rwJ$.
\end{lemma}

\begin{proof}
For each vertex $x$, take $D-d_{\rwJ}(x)$ copies of the label
$x$. Since $4|E(\rwJ)|\le ND/2$, the total number of labels,
counting multiplicities, is $ND-4|E(\rwJ)|\ge ND/2$ and is
divisible by four. Partition the labels into groups of four,
each to represent an added edge.

Choose a partition minimising the number of pairs of equal labels
within groups. Suppose some group contains at least two copies of
a label $x$. Since each label occurs at most $D$ times, at most $4D$ groups
contain a label from this group. As there are at least $ND/8$
groups, for large $N$ there is another group with disjoint labels.
Exchange one copy of $x$ with any label in that group. This creates no pair of equal labels in either group and removes
at least one such pair involving $x$, contrary to minimality.
Hence every group has four distinct labels.

Now choose, among all partitions with four distinct labels in each group, one minimising
$$
 \sum_{\{x,y\}\subseteq V(\rwJ)}\binom{\lambda(x,y)}2 ,
$$
where the codegree $\lambda(x,y)$ counts all edges containing both
$x$ and $y$, including the original and added edges. At this stage
coincident edges are counted with multiplicity, so the resulting
multihypergraph has degree exactly $D$ at every vertex. Suppose the
sum is positive. Since $\rwJ$ is linear, there is an added edge
$E$ containing a pair $x,y$ of codegree at least two.
Let $Z_E$ consist of the vertices of $E$ and all vertices sharing
an edge (original or added) with a vertex of $E$. As each vertex
of $E$ lies in $D$ edges, $|Z_E|\le4+12D$. Each label occurs
at most $D$ times, so at most $(4+12D)D=o(ND)$ added groups
meet $Z_E$. There are at least $ND/8$ added groups; hence an
added edge $E'$ disjoint from $Z_E$ exists.

Exchange $x\in E$ with any vertex $z\in E'$. Both groups still
have distinct labels. The six newly created pairs are
$\{z,w\}$ with $w\in E\setminus\{x\}$ and $\{x,w'\}$ with
$w'\in E'\setminus\{z\}$. These pairs are distinct, and their
codegrees increase from zero to one. No other codegree increases. In particular, the
codegree of $\{x,y\}$ decreases by one, so the sum strictly
decreases, a contradiction. Hence $\lambda(x,y)\le1$ for every
pair of distinct vertices. Thus the resulting hypergraph is a linear $D$-regular
$4$-uniform hypergraph on the same vertex set containing $\rwJ$,
with no repeated edges.
\end{proof}

\begin{lemma}\label{lem:greedy}
Fix $0<\eta<1/3$. Let $\rwJ$ be a linear $4$-uniform hypergraph on $N$
vertices with maximum degree at most $D/2$, where $4\mid D$ and
$N^\eta<D=o(N)$. There exists $\zeta=\zeta(\eta)>0$ with the following
property. For any positive integer $h$ satisfying
$$
 1\le t=\frac{hD^{1/3}}{N}\le\zeta(\log N)^{1/3},
 \qquad q=\exp(-t^3),
$$
there are disjoint vertex sets $A,S$ of sizes $h$ and $(1+o(1))Nq$,
respectively. Each edge of $\rwJ$ contained in $A\cup S$ meets $S$ in
at least two vertices. For $j=2,3,4$, let $\rwR_j$ be the $j$-uniform
hypergraph on $S$ with edge set
$\{E\cap S:E\in E(\rwJ),\ E\subseteq A\cup S,\ |E\cap S|=j\}$. Then
\begin{equation}\label{eq:deg}
 \Delta(\rwR_j)\le (1+o(1))D\binom{3}{j-1}q^{j-1}
                              \left(\frac hN\right)^{4-j}.
\end{equation}
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:complete}, extend $\rwJ$ to a linear
$D$-regular hypergraph $\mathcal H$ on the same vertex set.
Take $\zeta$ from Theorem~\ref{ext:bb}, and fix a realization
of the process on $\mathcal H$ satisfying its estimates at step
$h$. The sets $A=A_h$ and $S=S_h$ are disjoint and have the
required sizes.

Since $A$ is independent and every vertex of $S$ is open, each edge
of $\mathcal H$ contained in $A\cup S$ meets $S$ in at least two
vertices. By linearity, no two of these traces arising from distinct edges
are equal or comparable by inclusion, since either possibility
gives two original edges with at least two common vertices. Thus the traces are distinct and
inclusion-minimal and are edges of the residual hypergraph.
Restricting to traces of edges of $\rwJ$ can only decrease the
degrees. In particular, for $j=2,3,4$ and
$x\in S$,
$d_{\rwR_j}(x)\le d_j^{(h)}(x)$. Now \eqref{eq:deg} follows
from Theorem~\ref{ext:bb} and the identity
$$
 D^{(j-1)/3}t^{4-j}=D(h/N)^{4-j}.
$$
\end{proof}

Although the regular extension in Lemma~\ref{lem:complete}
need not preserve girth, the hypergraphs $\rwR_j$ in
Lemma~\ref{lem:greedy} are defined from $\rwJ$, which has
girth at least five in our application.

\subsection{Independent transversals}
A \emph{transversal} of a partition is a set containing exactly
one vertex from each part. For a simple bipartite graph $G$,
a \emph{configuration hypergraph} $\mathcal Q$ on $E(G)$ is a
hypergraph whose edges are forbidden matchings of $G$. For
$e\in E(G)$ and $v\in V(G)\setminus e$, let $c(e,v)$ count
the forbidden matchings containing $e$ and an edge incident
with $v$.
To obtain an independent transversal, we use the following special
case of the matching theorem of Delcourt and Postle~\cite{DP}.

\begin{theorem}[\protect{\cite{DP}}]\label{ext:dp}
Let $K$ be a sufficiently large integer and $G$ a simple bipartite
graph with parts $X,Y$. Suppose every vertex of $X$ has degree at
least $(1+K^{-1/40})K$ and every vertex of $Y$ has degree at most $K$.
Let $\mathcal Q$ be a configuration hypergraph of $G$ of girth at least five with all edge sizes in $\{2,3,4\}$. For each $j=2,3,4$, assume that every edge of
$G$ belongs to at most $K^{j-1}\log K/640$ forbidden matchings of
size $j$. If $c(e,v)\le(\log K)^6$ for every $e$ and $v\notin e$,
then $G$ has a matching covering $X$ that contains no forbidden matching.
\end{theorem}

This is Theorem~1.11 of \cite{DP} with $r=2$ and $g=4$: the
minimum degree exponent is $1/(20r)=1/40$, the coefficient in
the degree bound is $1/(20rg^2)=1/640$, and the mixed codegree
exponent is $2(g-1)=6$. The pair-codegree hypothesis of that
theorem holds automatically for a simple graph when $K$ is
sufficiently large.

\begin{lemma}\label{lem:transversal}
Let $\alpha=1/1000$ and let $u_0$ be a sufficiently large integer. Let $\rwC$ be a hypergraph of
girth at least five whose edges have sizes two, three or four. Partition
its vertex set into parts of size at least $2u_0$, with every edge meeting
each part in at most one vertex. Suppose that
\begin{itemize}
\item each vertex belongs to at most $\alpha u_0^{j-1}\log u_0$ edges of
size $j$, for $j=2,3,4$,
\item for each vertex $x$ and each part not containing $x$, at most three
edges containing $x$ meet that part.
\end{itemize}
Then the partition admits a transversal that is independent in $\rwC$.
\end{lemma}

\begin{proof}
The empty partition admits the empty transversal, so suppose
there is at least one part. For each part form a star with a new
centre and the vertices of that part as leaves. Let $G$ be the
disjoint union of these stars and identify each leaf with its
incident edge. As each edge of $\rwC$ meets each part in at most
one vertex, it corresponds to a matching in $G$. Let these
matchings be the edges of $\mathcal Q$.

We apply Theorem~\ref{ext:dp} with $K=u_0$ and $X$ the set of
centres. Each centre has degree at least
$2u_0\ge(1+u_0^{-1/40})u_0$, and every leaf has degree one.
The bijection between leaves and edges of $G$ induces an
isomorphism from $\rwC$ to $\mathcal Q$, preserving girth, edge
sizes and the number of edges of each size through a vertex.
The first hypothesis of the lemma therefore gives the required
degree bounds, since $\alpha=1/1000<1/640$.

It remains to check the mixed codegree condition. Let $e$ be
incident with a leaf $x$ and let $v\in V(G)\setminus e$.
If $v$ is a centre, it belongs to a different star from $x$,
and the second hypothesis gives $c(e,v)\le3$. If $v$ is a leaf,
linearity of $\rwC$ gives $c(e,v)\le1$. Both bounds are at most
$(\log u_0)^6$ for sufficiently large $u_0$.

By Theorem~\ref{ext:dp}, there is a matching covering every centre
and containing no forbidden matching. Its leaves form an independent
transversal of the original partition in $\rwC$.
\end{proof}

\section{Proof of the embedding theorem}\label{sec:upper}

We prove Theorem~\ref{thm:local} by first embedding the
high-degree vertices in a rainbow clique, then embedding the
intermediate-degree vertices using an independent transversal,
and finally extending the embedding to the remaining vertices.

\subsection{The degree partition and the initial clique}
Set $\eta=1/100$, take the corresponding constant $\zeta$ in
Lemma~\ref{lem:greedy}, and put $\alpha=1/1000$ as in
Lemma~\ref{lem:transversal}. Choose $\gamma>0$ such that
$$
 32\gamma<\min\{0.001,0.51\zeta^3\},
 \qquad 10^5\gamma\le0.002\alpha.
$$
Let $F$ be a graph with $m$ edges and at most $n$ vertices, and
let $\chi$ be an edge-colouring of $K_n$ satisfying
\eqref{eq:local}. Throughout the proof, assume that $m$ is
sufficiently large in terms of the fixed constants above; in
particular, $n\ge2$. Retain $R,M,p,B$ from
Subsection~\ref{sec:sample}, so that $d_i(x)\le pn$ for all
vertices $x$ and colours $i$, and set $D_0=R/\log m$.

Partition $V(F)$ according to the vertex degrees in $F$:
$$
 \begin{aligned}
 V_H&=\{u\in V(F):d_F(u)>R\},\\
 V_M&=\{u\in V(F):D_0<d_F(u)\le R\},\\
 V_L&=\{u\in V(F):d_F(u)\le D_0\}.
 \end{aligned}
$$
Since the sum of the degrees in $F$ is $2m$, we have
$R|V_H|\le2m$ and $D_0|V_M|\le2m$, so
$$
 |V_H|\le h:=\ceil{2R},\qquad |V_M|\le\ell:=\ceil{2R\log m}.
$$

Choose $P$ and $\rwJ$ as in Lemma~\ref{lem:sample}, and set
$D=4\ceil{B}$ and $t=hD^{1/3}/N$, where $N=|P|$. Since
$N\sim M$, $D\sim4M^3p$ and $h\sim2R$, we have
\begin{equation}\label{eq:scales}
 D=m^{0.03+o(1)},\qquad
 t^3=\frac{h^3D}{N^3}\sim32R^3p=32\gamma\log m.
\end{equation}
The choice of $D$ ensures $4\mid D$ and $\Delta(\rwJ)\le2B\le D/2$. Since
$N=m^{0.51+o(1)}$ and $\eta=1/100$, we have
$N^\eta=m^{0.0051+o(1)}<D=o(N)$. Moreover,
$$
 \frac{t^3}{\log N}\longrightarrow \frac{32\gamma}{0.51}
 <\zeta^3,
$$
while $t\to\infty$. Thus $1\le t\le\zeta(\log N)^{1/3}$ for
all sufficiently large $m$.

By Lemma~\ref{lem:greedy}, there are disjoint sets
$A,S\subseteq P$ with $|A|=h$ and $s:=|S|\sim Nq$, where
$q=\exp(-t^3)$, such that every edge of $\rwJ$ contained
in $A\cup S$ meets $S$ in at least two vertices. Thus $A$ is
independent in $\rwJ$ and spans a rainbow clique. The trace
hypergraphs $\rwR_j$ on $S$ satisfy \eqref{eq:deg}.

By \eqref{eq:scales}, the strict inequality $32\gamma<0.001$ and
$\ell\sim2m^{1/2}\log m$, we have, for all sufficiently large $m$,
\begin{equation}\label{eq:parts}
 s=m^{0.51-32\gamma+o(1)}\ge m^{0.509},
 \qquad u_0:=\left\lfloor\frac{s}{4\ell}\right\rfloor\ge m^{0.008}.
\end{equation}
Indeed, $s/(4\ell)\ge m^{0.009}/(9\log m)$ for large $m$,
which exceeds $m^{0.008}+1$.

\subsection{Embedding the intermediate-degree vertices}\label{sec:embedding}
We use random labels to construct candidate sets for the
intermediate-degree vertices. Enlarge $V_H$ and $V_M$ with
distinct dummy labels outside $V(F)$ to obtain disjoint sets
$L_H,L_M$ of sizes $h,\ell$, respectively. Choose a uniformly
random bijection from $A$ to $L_H$ and, independently, label each
vertex of $S$ independently and uniformly from $L_M$.
Each $u\in V_H$ has a unique image in $A$; for $u\in V_M$, let
$S_u$ consist of the vertices of $S$ labelled $u$.

For an edge $E\in E(\rwJ)$ contained in $A\cup S$, call
$E\cap S$ a \emph{conflict} if the four labels on $E$ are
distinct vertices of $F$ and some pair of disjoint edges of the
same colour on $E$ corresponds, under the labelling, to two
edges of $F$. Let $\rwC$ be the hypergraph on
$\bigcup_{u\in V_M}S_u$ whose edges are the conflicts. By
Lemma~\ref{lem:greedy}, every conflict has size two, three or
four, and the labels being distinct ensures that each conflict
meets each part $S_u$ in at most one vertex.

By the trace uniqueness in the proof of Lemma~\ref{lem:greedy},
each conflict comes from a unique edge of $\rwJ$. Replacing the
edges of a Berge cycle in $\rwC$ by their corresponding edges
in $\rwJ$, while retaining the distinct intersection vertices,
gives a Berge cycle in $\rwJ$ of the same length. Hence $\rwC$
has girth at least five.

For $x\in S$ and $j\in\{2,3,4\}$, let $X_j(x)$ denote the
number of conflicts of size $j$ containing $x$. Thus $X_j(x)=0$
if $x$ receives a dummy label. We next verify the remaining
hypotheses of Lemma~\ref{lem:transversal}.

\begin{lemma}\label{lem:conflict}
With probability $1-o(1)$ as $m\to\infty$, the following
assertions hold simultaneously.
\begin{enumerate}
\item[\textup{(i)}] $|S_u|\ge2u_0$ for every $u\in V_M$.
\item[\textup{(ii)}] For all $x\in S$ and $j=2,3,4$,
$X_j(x)\le\alpha u_0^{j-1}\log u_0$.
\item[\textup{(iii)}] For every $x\in S$ and every part $S_u$ not
containing $x$, at most three conflicts through $x$ meet $S_u$.
\end{enumerate}
\end{lemma}

\begin{proof}
For (i), fix $u\in V_M$. Then $|S_u|$ has binomial distribution
with parameters $s$ and $1/\ell$ and mean
$s/\ell\ge4u_0$. Since $2u_0\le s/(2\ell)$, the lower-tail
Chernoff bound with relative deviation $1/2$, followed by the
union bound over at most $\ell$ vertices, gives
$$
 \Pr\bigl(\exists u\in V_M:\ |S_u|<2u_0\bigr)
 \le\ell\exp(-s/(8\ell))\le\ell\exp(-u_0/2)=o(1).
$$

For (ii) and (iii), define the following sets for each $x\in S$
before exposing any labels:
$$
 \mathcal E_x=\{E\in E(\rwJ):x\in E\subseteq A\cup S\},\qquad
 B_x=\bigcup_{E\in\mathcal E_x}(E\setminus\{x\}).
$$
Let $A_x=B_x\cap A$ and $T_x=B_x\cap S$. By linearity, the
sets $E\setminus\{x\}$ for $E\in\mathcal E_x$ are pairwise
disjoint; hence $|B_x|=3|\mathcal E_x|\le3\Delta(\rwJ)\le3D$.
In particular, $|A_x|,|T_x|\le3D$.

For (ii), fix $x\in S$ and condition on $x$ having label
$u\in V_M$. In an auxiliary model, give the vertices of $A_x$
independent uniform labels from $L_H$ instead of sampling
without replacement, independently of the original labels on
$S\setminus\{x\}$. Write $\Pr_{\mathrm{ind}}$ and
$\rwE_{\mathrm{ind}}$ for probability and expectation under
this model, and $\Pr_{\mathrm{perm}}$ for probability under
the original model; all are conditional on $x$ having label
$u$. The variable $X_j(x)$ depends only on labels in
$B_x\cup\{x\}$.

In the auxiliary model, whether an edge $E\in\mathcal E_x$
gives rise to a conflict depends only on the labels on
$E\setminus\{x\}$. These sets are disjoint, so the corresponding
indicators are mutually independent. By trace uniqueness,
$X_j(x)$ is their sum over edges with traces of size $j$.

Fix $E\in\mathcal E_x$ with $|E\cap S|=j$. There are at most
three monochromatic perfect matchings on $E$. For any fixed
such matching to give rise to a conflict, the vertex matched
to $x$ must receive the label of a neighbour of $u$ in $F$,
giving at most $d_F(u)\le R$ choices. The other two vertices, in a fixed order, must receive one of the
$2m$ ordered adjacent pairs of vertices of $F$. Ignoring distinctness and the restrictions on label classes
can only increase the count. The auxiliary model has
$h^{4-j}\ell^{j-1}$ equally likely assignments of labels to
the vertices of $E\setminus\{x\}$. Taking the union over the
at most three matchings gives
\begin{equation}\label{eq:retention}
 \Pr_{\mathrm{ind}}(E\text{ yields a conflict})
 \le\frac{6Rm}{h^{4-j}\ell^{j-1}}.
\end{equation}

The number of edges of $\mathcal E_x$ with traces of size $j$
is $d_{\rwR_j}(x)\le\Delta(\rwR_j)$, by trace uniqueness.
Combining \eqref{eq:deg} and \eqref{eq:retention} by linearity
of expectation, and using $Rm=R^3$ and $s\sim Nq$, we obtain
\begin{align}
 \mu_j:=\rwE_{\mathrm{ind}} X_j(x)
 &\le (1+o(1))D\binom{3}{j-1}q^{j-1}
    \left(\frac hN\right)^{4-j}
    \frac{6R^3}{h^{4-j}\ell^{j-1}} \notag\\
 &=(1+o(1))\,6\binom{3}{j-1}\frac{DR^3}{N^3}
       \left(\frac{s}{\ell}\right)^{j-1}
 \le 10^5\gamma u_0^{j-1}\log m. \label{eq:mean}
\end{align}
For the last inequality, \eqref{eq:scales} gives
$DR^3/N^3\sim4\gamma\log m$, while the definition of $u_0$
gives $4u_0\le s/\ell<4(u_0+1)\le5u_0$ for $u_0\ge4$.
Since $6\binom{3}{j-1}\cdot4\cdot5^{j-1}\le
6\cdot3\cdot4\cdot5^3=9000<10^5$, the last inequality holds
for sufficiently large $m$, uniformly in $x,u,j$, after absorbing
the $1+o(1)$ factors.

Set $a_j=\alpha u_0^{j-1}\log u_0$. By \eqref{eq:parts} and
our choice of $\gamma$,
$$
 \mu_j\le 10^5\gamma u_0^{j-1}\log m
 \le 0.002\alpha u_0^{j-1}\log m\le a_j/4.
$$
If $\mu_j=0$, then $X_j(x)=0$ almost surely. Otherwise the
upper-tail Chernoff bound for a sum of mutually independent
indicators yields
$$
 \Pr_{\mathrm{ind}}(X_j(x)>a_j)
 \le(\mathrm e\mu_j/a_j)^{a_j}\le(\mathrm e/4)^{a_j}.
$$

To return to the original labelling, let $I_x$ be the event
that the labels on $A_x$ are distinct. As $|A_x|\le3D$ and
$D^2/h=m^{-0.44+o(1)}$, a union bound over pairs of vertices
gives
$$
 \Pr_{\mathrm{ind}}(I_x)\ge1-\binom{|A_x|}{2}/h
 \ge1-\binom{3D}{2}/h=1-o(1).
$$

Conditional on $I_x$, the labels on $A_x$ form a uniform injection
into $L_H$, which has the same distribution as the restriction of
a uniform bijection from $A$ to $L_H$. Since $I_x$ depends only on
the labels on $A_x$, the distribution of the labels on $S$ is
unchanged. It follows that
$$
 \Pr_{\mathrm{perm}}(X_j(x)>a_j)
 =\Pr_{\mathrm{ind}}(X_j(x)>a_j\mid I_x)
 \le \frac{(\mathrm e/4)^{a_j}}{\Pr_{\mathrm{ind}}(I_x)} .
$$

The estimate is uniform in $u\in V_M$; if $x$ has a dummy
label, then $X_j(x)=0$. Averaging over the label of $x$ and
taking the union bound over the $s$ choices of $x$ and the
three choices of $j$, the probability that (ii) fails is
at most
$$
 (1+o(1))3s(\mathrm e/4)^{\alpha u_0\log u_0}=o(1).
$$
Here we use $a_j\ge\alpha u_0\log u_0$, $s\le M$ and
$u_0\ge m^{0.008}$.

For (iii), suppose that four distinct conflicts containing $x$
meet a part $S_u$ not containing $x$. By linearity, the four
corresponding edges of $\rwJ$ are disjoint outside $x$, so
at least four distinct vertices in $T_x$ have label $u$.
Since $T_x$ is fixed before labelling, any four prescribed
vertices in it receive a prescribed label $u$ with probability
$\ell^{-4}$. Taking the union over $x\in S$, $u\in V_M$ and
four vertices in $T_x$, the probability that (iii) fails is at most
$$
 s\ell\binom{3D}{4}\ell^{-4}
 =O(sD^4/\ell^3)
 \le m^{-0.87+o(1)}=o(1),
$$
where we used $s\le M$, $\ell\ge2R$ and \eqref{eq:scales}.
Combining these estimates proves the lemma, uniformly over the
admissible graphs $F$ and host colourings as $m\to\infty$, with
the fixed constants above.
\end{proof}

Fix a labelling satisfying Lemma~\ref{lem:conflict}.
By the construction of $\rwC$, \eqref{eq:parts} and
Lemma~\ref{lem:conflict}, Lemma~\ref{lem:transversal} yields an
independent transversal $T$ of the parts $S_u$, $u\in V_M$. When $V_M=\varnothing$,
take $T=\varnothing$.

Map $u\in V_H$ to the vertex of $A$ labelled $u$ and
$u\in V_M$ to the unique vertex of $T\cap S_u$. This map is
injective since $A\cap S=\varnothing$ and the candidate sets
are disjoint. If two distinct edges of $F[V_H\cup V_M]$ have
images of the same colour, these images are disjoint by the
properness of the colouring of $K_n[P]$. Their four endpoints
form an edge $E$ of $\rwJ$ contained in $A\cup T$. By the
definition of a conflict and Lemma~\ref{lem:greedy}, $E\cap S$
is an edge of $\rwC$ of size at least two, contained in $T$, contradicting the independence of $T$.
Hence the map is a rainbow embedding of $F[V_H\cup V_M]$
into $K_n[P]$.

\subsection{Extending the embedding}\label{sec:extension}

To extend the rainbow embedding to $V_L$, each new image must
give incident edges of distinct colours not previously used.
We control coincidences among these colours by weighting pairs
of vertices according to their common neighbours later in the
embedding order (see also \cite{lean} for related work).
For any colouring with $d_i(x)\le pn$ for all $x,i$, we use $\rho$ as
defined in Subsection~\ref{sec:sample}; the proof of
\eqref{eq:rho} requires only this local bound, not the
particular choices of $M$ and $B$.

\begin{lemma}\label{lem:extend}
Let $F$ be an $m$-edge graph on at most $n$ vertices, where
$n\ge1$, and let $\chi$ be an edge-colouring of $K_n$ with
$d_i(x)\le pn$ for all $x,i$, where $p>0$. Let
$W_0\subseteq V(F)$ consist of nonisolated vertices of $F$, and
fix a rainbow embedding $a\mapsto x_a$ of $F[W_0]$ into $K_n$.
Suppose $V(F)\setminus W_0$ admits an ordering after $W_0$ in
which every vertex outside $W_0$ has at most $d$ earlier neighbours,
where $d\ge0$. Put
$\sigma=\sum_{\{a,b\}\subseteq W_0}\rho(x_a,x_b)$.
If
$$
 \frac14+\frac{2m}{n}+3pmd+\sigma<1,
$$
then the embedding extends to a rainbow copy of $F$.
\end{lemma}

\begin{proof}
Put $U=V(F)\setminus W_0$. Extend an arbitrary ordering of $W_0$
by the prescribed ordering of $U$, placing the isolated vertices
last. This does not change the number of earlier neighbours of
any vertex. For $u\in U$, write $N^-(u)$ for its earlier
neighbours and $d^-(u)=|N^-(u)|\le d$. For each unordered pair of distinct vertices
$\{a,b\}\subseteq V(F)$ define
$$
 w(a,b)=|\{u\in U:\{a,b\}\subseteq N^-(u)\}|.
$$
Each edge is counted at most once in
$\sum_{u\in U}d^-(u)\le m$. Counting pairs of earlier
neighbours and using $d^-(u)\le d$ yields
\begin{equation}\label{eq:weight}
 \sum_{\{a,b\}\subseteq V(F)}w(a,b)
 =\sum_{u\in U}\binom{d^-(u)}2
 \le\frac d2\sum_{u\in U}d^-(u)\le\frac{md}{2}.
\end{equation}

We embed the nonisolated vertices of $U$ in order. For a rainbow
embedding of an initial segment $W\supseteq W_0$, define
the potential
$$
 \Phi(W)=
   \sum_{\substack{\{a,b\}\subseteq W\\ \{a,b\}\cap U\ne\varnothing}}
        w(a,b)\rho(x_a,x_b).
$$
Pairs contained in $W_0$ are omitted because their contribution
is controlled separately by $\sigma$. In particular, $\Phi(W_0)=0$.

For a fixed current embedding and the next nonisolated vertex
$u$, choose $Y$ uniformly from $V(K_n)$, including the occupied
vertices, and put
$$
 L_u(Y)=\sum_{a\in W}w(a,u)\rho(x_a,Y).
$$
The convention $\rho(x,x)=0$ makes $L_u(Y)$ well-defined even
for occupied vertices. For an unused $Y$, mapping $u$ to $Y$
increases $\Phi$ by $L_u(Y)$. By \eqref{eq:rho} and linearity
of expectation, $\rwE L_u(Y)\le p\sum_{a\in W}w(a,u)$
conditional on the current embedding. We require the new image
to be unused, preserve the rainbow property, and satisfy
\begin{equation}\label{eq:increment}
 L_u(Y)\le4p\sum_{a\in W}w(a,u).
\end{equation}
By Markov's inequality the probability of violating
\eqref{eq:increment} is at most $1/4$. If the sum on the right
is zero, then $L_u(Y)=0$ for every $Y$, so there is no violation.

Each embedded pair with at least one endpoint in $U$ contributes
to the increment of the potential exactly when its later endpoint
is embedded. Since $\Phi(W_0)=0$, summing \eqref{eq:increment}
over the accepted images and applying \eqref{eq:weight} gives
\begin{equation}\label{eq:phi}
 \Phi(W)\le4p\sum_{\{a,b\}\subseteq V(F)}w(a,b)\le2pmd .
\end{equation}

Suppose inductively that the current embedding is rainbow and
all choices made after embedding $W_0$ satisfy
\eqref{eq:increment}. By \eqref{eq:phi}, $\Phi(W)\le2pmd$.
As only nonisolated vertices have been embedded, at most $2m$
host vertices are occupied, so $Y$ is occupied with probability
at most $2m/n$.

At most $m$ colours occur on the embedded edges. For each
$a\in N^-(u)$, at most $mpn$ vertices distinct from $x_a$ are
joined to $x_a$ by an edge of a previously used colour. A union
bound over the at most $d$ earlier neighbours shows that the
probability that $Y$ is unused but a new edge has a previously
used colour is at most $dmp$.

For a pair $\{a,b\}\subseteq N^-(u)$, the probability that $Y$
is unused and $\chi(x_aY)=\chi(x_bY)$ is at most $\rho(x_a,x_b)$.
By the union bound the probability of any repetition between new
edges is at most $\sum_{\{a,b\}\subseteq N^-(u)}\rho(x_a,x_b)$.
Pairs contained in $W_0$ contribute at most $\sigma$. For each
remaining pair $\{a,b\}$, we have $w(a,b)\ge1$ because $u\in U$
is a common later neighbour of $a,b$. The remaining contribution
is therefore at most $\Phi(W)$.

By the union bound, the probability that $Y$ is occupied, violates
\eqref{eq:increment} or fails to preserve the rainbow property
is at most
$$
 \frac14+\frac{2m}{n}+dmp+\sigma+\Phi(W)
 \le \frac14+\frac{2m}{n}+3pmd+\sigma<1.
$$
Hence a suitable image exists at every step of the induction,
starting from the given rainbow embedding of $F[W_0]$. Once all
nonisolated vertices are embedded, the remaining isolated
vertices can be mapped to unused vertices of $K_n$, since
$|V(F)|\le n$.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:local}]
Put $W_0=V_H\cup V_M$ and take the rainbow embedding of
$F[W_0]$ from Subsection~\ref{sec:embedding}. Its image is
contained in $P$, so injectivity, nonnegativity of $\rho$
and \eqref{eq:pool} give
$$
 \sigma=\sum_{\{a,b\}\subseteq W_0}\rho(x_a,x_b)
 \le\sum_{\{x,y\}\subseteq P}\rho(x,y)\le1/16.
$$

Every vertex of $W_0$ has positive degree in $F$ for large $m$.
As vertices of $V_L$ have degree at most $D_0$, any ordering
of $V_L$ after $W_0$ satisfies the ordering condition of
Lemma~\ref{lem:extend} with $d=D_0$. Since $R^2=m$ and
$p=\gamma\log m/R^3$, we have $pmD_0=\gamma$.
Also $1/n\le p$ by Subsection~\ref{sec:sample}, so
$2m/n\le2mp=2\gamma\log m/R=o(1)$. Consequently,
$$
 \frac14+\frac{2m}{n}+3pmD_0+\sigma
 \le\frac5{16}+3\gamma+o(1)<1
$$
since $5/16+3\gamma<1$ by the choice of $\gamma$.
Lemma~\ref{lem:extend} extends the
embedding to a rainbow copy of $F$, as required.
\end{proof}

\section{Sharpness and applications}\label{sec:lower}

In this section, we complete the proofs of Theorem~\ref{thm:main}
and Corollary~\ref{cor:local} by establishing the lower bounds, and
derive further consequences of the embedding theorem.

\subsection{Completely balanced colourings}
An edge-colouring of $K_n$ with $k$ colours is \emph{completely
balanced} if $d_i(x)=(n-1)/k$ for every vertex $x$ and every colour
$i$. Such a colouring satisfies \eqref{eq:balance} whenever
$n\ge1/\eps$. Hence to show that $k(K_r)>L$, it suffices to
construct, for every positive integer $k\le L$, completely
balanced colourings with $k$ colours of arbitrarily large
complete graphs containing no rainbow $K_r$.

For related constructions of completely balanced colourings
without rainbow cliques, see \cite{AC,CW,six}. The construction
below uses random grouping and the lexicographic product of
colourings from \cite{AC}; see also \cite{AJMP} for locally
bounded colourings.

\begin{lemma}\label{lem:lower}
For all sufficiently large integers $r$ and every integer
$k$ with $1\le k\le r^3/(200\log r)$, there exist completely
balanced edge-colourings with $k$ colours of arbitrarily large
complete graphs containing no rainbow copy of $K_r$.
\end{lemma}

\begin{proof}
Let $\rwZ_s$ denote the integers modulo $s$. Put $N=4k+1$
and take $V(K_N)=\rwZ_N$. For $d=1,\ldots,2k$, let
$E_d$ be the set of edges $\{x,y\}$ with $y-x\equiv\pm d\pmod N$.
The sets $E_1,\ldots,E_{2k}$ partition $E(K_N)$ into spanning
$2$-regular subgraphs: each nonzero residue lies in a unique pair
$\{d,-d\}$ with $1\le d\le2k$, and the two neighbours of a vertex
$x$ in $E_d$ are $x+d$ and $x-d$. Choose uniformly at random an assignment of the $2k$ difference
classes to the $k$ colours, with exactly two classes per colour.
Every colour class is $4$-regular, so the colouring is completely
balanced.

Put $a=\binom r2$. If $k<a$, no such colouring contains a
rainbow $K_r$; assume that $k\ge a$. Fix an $r$-set of vertices.
It cannot span a rainbow clique if two edges lie in the same
difference class. Otherwise, the colours on its $a$ distinct
difference classes are distributed as $a$ draws without
replacement from a multiset with two copies of each colour. Conditional on the first $i$ draws having
distinct colours, exactly $i$ of the remaining $2k-i$ copies
have a previously drawn colour. It follows that the probability
that a given $r$-set spans a rainbow clique is at most
$$
 \prod_{i=0}^{a-1}\left(1-\frac{i}{2k-i}\right)
 \le \exp\left(-\sum_{i=0}^{a-1}\frac{i}{2k}\right)
 =\exp\left(-\frac{a(a-1)}{4k}\right).
$$

For all sufficiently large $r$, uniformly over the specified
range of $k$, we have $N=4k+1\le r^4$ and hence
$\log N\le4\log r$. Also $a(a-1)\ge r^4/8$.
By linearity of expectation, the expected number of rainbow
$r$-sets is at most
$$
 \binom Nr\exp\left(-\frac{a(a-1)}{4k}\right)
 \le\exp\left(\left(4-\frac{200}{32}\right)r\log r\right)<1.
$$
Thus some assignment has no rainbow $K_r$ when $k\ge a$.
Together with the case $k<a$, this gives a completely balanced
colouring $\chi_0$ of $K_N$ with $k$ colours and no rainbow
$K_r$ for each $k$ in the stated range.

For the extension to arbitrarily large complete graphs, take
$\rwZ_N^j$ as the vertex set, where $j$ is a positive integer.
Colour the edge joining two distinct words by the colour in
$\chi_0$ of the edge joining their entries in the first
coordinate in which they differ.

Fix a word and a colour. If another word first differs from
the given word in coordinate $i$, there are four choices for
its entry in that coordinate giving the specified colour and
$N^{j-i}$ choices for its subsequent entries. The degree of
each vertex in each colour class is therefore
$$
 4\sum_{i=1}^j N^{j-i}
 =4\frac{N^j-1}{N-1}
 =\frac{N^j-1}{k}.
$$
The colouring is therefore completely balanced and uses the
same $k$ colours.

Suppose that $r$ words span a rainbow clique, and let $i$
be the first coordinate in which their entries are not all
equal. If two words agree in coordinate $i$, choose a third
with a different entry there. The two edges from the first two
words to the third have the same colour, a contradiction.
Thus all $r$ entries in coordinate $i$ are distinct. Every pair of the words first
differs at coordinate $i$, so the corresponding $r$ symbols
span a rainbow $K_r$ under $\chi_0$, again a contradiction.
As $N^j\to\infty$ with $k$ fixed, the construction proves
the lemma.
\end{proof}

\subsection{The edge threshold and the local anti-Ramsey number}
Recall the graph $F_m^\ast\in\Fm$ defined in Section~1, whose
clique has order $r\sim\sqrt{2m}$, so that
$\log r\sim\tfrac12\log m$.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
For the upper bound, let $m$ be sufficiently large and take
$\gamma>0$ from Theorem~\ref{thm:local}. Given any graph $F$
with $m$ edges, put $k=\ceil{2m^{3/2}/(\gamma\log m)}$
and choose $0<\eps\le\min\{1/k,1/|V(F)|\}$.
Consider an edge-colouring of $K_n$ with $k$ colours satisfying
\eqref{eq:balance}.
Then $n\ge1/\eps\ge|V(F)|$ and, by \eqref{eq:convert},
$$
 d_i(x)\le2n/k\le\gamma n\log m/m^{3/2}
$$
for every vertex $x$ and every colour $i$. Hence
Theorem~\ref{thm:local} guarantees a rainbow copy of $F$ in every
such colouring, so $k(F)\le k$. As $k$ is independent of $F$,
we have $\ke(m)=O(m^{3/2}/\log m)$.

For the lower bound, fix an integer $1\le k\le
r^3/(200\log r)$ and any $\eps>0$. By Lemma~\ref{lem:lower},
there is a completely balanced colouring with $k$ colours of
some $K_n$ with $n\ge1/\eps$ and no rainbow $K_r$. This
colouring satisfies \eqref{eq:balance} but contains no
rainbow $F_m^\ast$, since $K_r\subseteq F_m^\ast$.
As this holds for every such $k$ and every $\eps>0$,
we obtain
$$
 \ke(m)\ge k(F_m^\ast)>\frac{r^3}{200\log r}
 =\Omega\!\left(\frac{m^{3/2}}{\log m}\right).
$$
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:local}]
Take $\gamma$ from Theorem~\ref{thm:local}. For any positive
integer $b$, put $n=\ceil{bm^{3/2}/(\gamma\log m)}$.
As $b\ge1$ and $\sqrt m/\log m\to\infty$, we have
$n\ge2m\ge|V(F)|$ for all $F\in\Fm$ when $m$ is sufficiently
large, independently of $b$.
Every locally $b$-bounded edge-colouring of $K_n$ satisfies
\eqref{eq:local}, because $b\le\gamma n\log m/m^{3/2}$.
Theorem~\ref{thm:local} therefore gives $g(b,F)\le n$ for
every $F\in\Fm$.

For the lower bound, use $K_r\subseteq F_m^\ast$ and
Theorem~\ref{ext:ajmp} to obtain
$$
 \max_{F\in\Fm}g(b,F)\ge g(b,F_m^\ast)\ge g(b,K_r)
 \ge c\,\frac{br^3}{\log r},
$$
where $c>0$ is absolute. Since
$r^3/\log r\sim4\sqrt2\,m^{3/2}/\log m$, this gives the
required lower bound. Both estimates have absolute implicit
constants and hold for all sufficiently large $m$ independently
of $b$.
\end{proof}

\subsection{Degree and size anti-Ramsey numbers}
The embedding theorem also gives bounds on anti-Ramsey numbers
in arbitrary host graphs. The \emph{degree anti-Ramsey number}
$\ARd(F)$ and the \emph{size anti-Ramsey number} $\ARs(F)$ are
the minima of $\Delta(G)$ and $|E(G)|$, respectively, taken over
all graphs $G$ such that every proper edge-colouring of $G$
contains a rainbow copy of $F$~\cite{Alon,GH}.

Alon~\cite{Alon} determined the orders of magnitude of the
degree and size anti-Ramsey numbers of complete graphs, using the
local anti-Ramsey bound for cliques. We recall these estimates.

\begin{theorem}[\protect{\cite{Alon,AJMP}}]\label{ext:alon}
As $r\to\infty$,
$$
 \ARd(K_r)=\Theta\left(\frac{r^3}{\log r}\right)
 \quad\text{and}\quad
 \ARs(K_r)=\Theta\left(\frac{r^6}{(\log r)^2}\right).
$$
\end{theorem}

\begin{corollary}\label{cor:degree}
As $m\to\infty$,
$$
 \max_{F\in\Fm}\ARd(F)=\Theta\!\left(\frac{m^{3/2}}{\log m}\right),
 \qquad
 \max_{F\in\Fm}\ARs(F)=\Theta\!\left(\frac{m^3}{(\log m)^2}\right).
$$
\end{corollary}

\begin{proof}
For each $F\in\Fm$, every proper edge-colouring of $K_{g(1,F)}$ contains a rainbow copy of $F$. Hence
$$
 \ARd(F)\le g(1,F)-1,\qquad \ARs(F)\le\binom{g(1,F)}2.
$$
Applying Corollary~\ref{cor:local} with $b=1$ gives
$$
 \ARd(F)=O\!\left(\frac{m^{3/2}}{\log m}\right),
 \qquad
 \ARs(F)=O\!\left(\frac{m^3}{(\log m)^2}\right),
$$
uniformly over $F\in\Fm$.

Conversely, since $K_r\subseteq F_m^\ast$, we have
$$
 \ARd(F_m^\ast)\ge\ARd(K_r),\qquad
 \ARs(F_m^\ast)\ge\ARs(K_r).
$$
Since $F_m^\ast\in\Fm$, $r\sim\sqrt{2m}$ and
$\log r\sim\tfrac12\log m$, Theorem~\ref{ext:alon} gives
lower bounds of the required orders of magnitude.
\end{proof}

For comparison, Gilboa and Hefetz~\cite{GH} proved that a graph
$F$ of order $v$, size $m$ and degeneracy $d$ satisfies
$g(1,F)\le dm-d+v$. Combining this bound with
Corollary~\ref{cor:degree} and taking complete graphs as hosts gives,
for some absolute constant $C>0$ and all sufficiently large $m$,
$$
\begin{aligned}
 \ARd(F)&\le
 \min\left\{dm-d+v-1,\ C\frac{m^{3/2}}{\log m}\right\},\\
 \ARs(F)&\le
 \min\left\{\binom{dm-d+v}{2},\ C\frac{m^3}{(\log m)^2}\right\}.
\end{aligned}
$$
Since $v\le2m$ and $\binom{d+1}{2}\le m$ for $F\in\Fm$,
the first terms give uniform upper bounds of order $m^{3/2}$
and $m^3$, respectively. The second terms improve these by factors
of $\log m$ and $(\log m)^2$, respectively, in the worst case,
and give the correct orders of magnitude.
The new upper bounds are asymptotically smaller than the
degeneracy-based bounds whenever $d/(\sqrt m/\log m)\to\infty$.

\subsection{Graphs of bounded degeneracy}
For fixed $b$ and $d$, Gilboa and Hefetz~\cite{GH} state an
upper bound linear in the number of edges for $d$-degenerate
graphs. We derive independent upper bounds from
Lemma~\ref{lem:extend}, which controls colour repetitions
among the newly embedded edges, and match them in order of
magnitude for fixed $d$ by elementary lower bounds.
See \cite{lean} for related work on completely balanced
colourings.

\begin{proposition}\label{prop:deg}
Let $b,d$ be positive integers and let $F\in\Fm$ be $d$-degenerate,
where $m\ge1$. Then
$$
 b(m-1)+1\le g(b,F)\le7bdm
 \qquad\text{and}\qquad
 m\le k(F)\le5dm .
$$
\end{proposition}

\begin{proof}
For $m=1$, both lower bounds follow from the definitions.
Suppose $m\ge2$ and put $L=b(m-1)$.
Label the vertices of $K_L$ by $\rwZ_L$, partition the residues
into $m-1$ sets of size $b$, and colour the edge $xy$ by the
set containing the residue $x+y$. For each fixed $x$, the map $y\mapsto x+y$ is injective,
so the colouring is locally $b$-bounded. As at most $m-1$
colours are used, there is no rainbow copy of $F$. Hence
$g(b,F)\ge L+1=b(m-1)+1$; otherwise, restricting the
colouring to $g(b,F)$ vertices would give a rainbow copy of
$F$.

For each positive integer $k<m$ and each positive integer $t$,
take the complete graph with vertex set $\rwZ_{2kt+1}$.
As in Lemma~\ref{lem:lower}, partition its $kt$ difference
classes, each a spanning $2$-regular subgraph, into $k$
groups of $t$ classes and assign one colour to each group.
Every colour class is $2t$-regular, so the colouring is
completely balanced. For any fixed $\eps>0$,
choose $t$ large enough that $2kt+1\ge1/\eps$. This colouring
satisfies \eqref{eq:balance} and uses fewer than $m$ colours,
so it cannot contain a rainbow copy of $F$. As this works
for every positive integer $k<m$ and every $\eps>0$,
we have $k(F)\ge m$.

For the upper bounds, take a degeneracy ordering of $F$,
in which each vertex has at most $d$ earlier neighbours.
We apply Lemma~\ref{lem:extend} with this ordering and
$W_0=\varnothing$, so $\sigma=0$.

First, let $n=7bdm$ and consider an arbitrary locally
$b$-bounded edge-colouring of $K_n$. Put $p=b/n$.
Since $b,d\ge1$ and $F$ has no isolated vertices,
$n\ge2m\ge|V(F)|$. Moreover,
$$
 \frac14+\frac{2m}{n}+3pmd
 =\frac14+\frac{2}{7bd}+\frac37\le\frac{27}{28}<1.
$$
Thus Lemma~\ref{lem:extend} gives a rainbow copy of $F$, and
$g(b,F)\le7bdm$.

For the upper bound on $k(F)$, choose $k=5dm$ and
$\eps=1/(10k)$. Consider any edge-colouring of $K_n$ with
$k$ colours satisfying \eqref{eq:balance}. Then
$n\ge1/\eps=10k\ge2m\ge|V(F)|$. Summing
\eqref{eq:balance} over the colours other than $i$ gives
$$
 d_i(x)\le n-1-(k-1)(1-\eps)n/k
 \le (1+(k-1)\eps)n/k\le\frac{11n}{10k}.
$$
With $p=11/(10k)$, we obtain
$$
 \frac14+\frac{2m}{n}+3pmd
 \le\frac14+\frac{1}{25d}+\frac{33}{50}
 \le\frac{19}{20}<1.
$$
By Lemma~\ref{lem:extend}, every such colouring contains a
rainbow copy of $F$, so $k(F)\le5dm$.
\end{proof}

Combining Proposition~\ref{prop:deg} with Theorem~\ref{thm:main}
and Corollary~\ref{cor:local} gives, for every $d$-degenerate
graph $F\in\Fm$ with $m\ge2$,
$$
 \max\left\{\frac{g(b,F)}b,k(F)\right\}
 =O\!\left(m\min\left\{d,\frac{\sqrt m}{\log m}\right\}\right),
$$
uniformly in $b$, $d$ and $F$. In particular, when $d$ is
the degeneracy of $F$ and $d/(\sqrt m/\log m)\to\infty$, the
upper bound on $g(b,F)$ is $o(bdm)$, uniformly in $b$.
This improves asymptotically on the bound $bdm-bd+|V(F)|$
stated in~\cite{GH}. For fixed $d\ge1$, the order $bm$ of
$g(b,F)$ is already implied by that bound and the elementary
lower bound in Proposition~\ref{prop:deg}. The proposition
gives an independent proof of this order of magnitude, as well
as the estimate $k(F)=\Theta_d(m)$, uniformly over all
$d$-degenerate graphs $F\in\Fm$ and all integers $b\ge1$ as
$m\to\infty$.

\section*{Declaration of generative AI and AI-assisted technologies}
During the preparation of this manuscript, the authors used a large language model
to assist with checking arguments, organizing the exposition and
editing the language. The authors are responsible for the mathematical
statements, proofs, references and final text.

\end{document}